\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\usepackage[hidelinks,unicode]{hyperref}
\hypersetup{
  pdftitle={Equivalence of Hastings's Cubical and Geometric Systolic
    Conjectures and a Reduction to Koszul Chain Isomorphisms},
  pdfauthor={Kachon Ng},
  pdfsubject={Systolic geometry of flat tori and the weight of chain isomorphisms},
  pdfkeywords={flat tori, systolic geometry, lattices, Koszul complexes, quantum codes, quantum coding}
}

\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F_2}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\covol}{covol}

\DeclareMathOperator{\pr}{pr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\wt}{wt}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\id}{id}

\begin{document}

\title[Hastings's systolic conjectures and Koszul complexes]%
{Equivalence of Hastings's Cubical and Geometric Systolic Conjectures
and a Reduction to Koszul Chain Isomorphisms}
\author{Kachon Ng}
\email{kachonng.wjj@gmail.com}

\begin{abstract}
We prove that Hastings's cubical and geometric systolic conjectures
are equivalent and reduce both to a weight inequality for Koszul
chain isomorphisms.  The geometric conjecture asks whether the mod-two
$q$-systole of every flat $2q$-torus is at least $c^{2q}$ times the
least volume of a $q$-dimensional subtorus for some absolute $c>0$.
For period lattices contained in $\mathbb Z^{2q}$, the cubical
conjecture asks for the same bound on the number of cells in
every homologically nontrivial cubical $q$-cycle.  In dimension
$N=6q$, the algebraic criterion asks whether every chain isomorphism
between two specified Koszul complexes over a finite group algebra
has total Hamming weight at least $(c')^N$ times the minimum
covolume of a rank-$(N/2)$ sublattice of the associated graph
lattice, for an absolute $c'>0$.  One power-of-two modulus of
polynomial size suffices in each dimension.  Both comparison
factors are at most $2^q$.
\end{abstract}

\maketitle

\section{Introduction}

A flat torus contains totally geodesic subtori in every dimension.
How much volume can one save by replacing a least-volume subtorus
by an arbitrary homologically nontrivial cycle with coefficients
modulo two?  In his work on quantum codes, Hastings formulated two
conjectures about this question in middle dimension
\cite[Conjectures~1 and~2]{Hastings}.  The geometric
conjecture allows arbitrary flat tori and smooth cycles.  The
cubical conjecture requires integer periods and counts the unit
cells of a cubical cycle.  We prove that these conjectures are
equivalent.  We also show that both are equivalent to a uniform
lower bound on the total Hamming weight of chain isomorphisms
between two explicit Koszul complexes.

\subsection{The two systoles}
Write $\F$ for the field of two elements.  For a full lattice
$L\subset\R^m$ let $T_L=\R^m/L$ with its Euclidean metric, and set
\[
 \Delta_k(L)=\min\bigl\{
   \norm{v_1\wedge\cdots\wedge v_k}\mid
   v_i\in L,\quad v_1\wedge\cdots\wedge v_k\ne 0\bigr\}.
\]
Here the norm is the square root of the Gram determinant.  We
use Euclidean operator norms for linear maps throughout.  The
minimum is attained since $\bigwedge^k L$ is discrete.  It is the
least volume of a $k$-dimensional subtorus of $T_L$, since passing
to a saturated subgroup can only decrease covolume.  In Hastings's
notation it is $\covol(L)^{k/m}\gamma_{m,k}(L)^{1/2}$
\cite[Definition~4]{Hastings}.

Call a cycle \emph{essential} if its class in $H_k(T_L,\F)$ is
nonzero.  Let $s_k(L)$ be the infimum of the masses of essential
smooth singular $k$-cycles, with the volumes of the simplices counted
parametrically.  Section~\ref{sec:transfer} justifies the use of
polyhedral cycles, and Remark~\ref{rem:currents} treats currents in
middle dimension.  A saturated subgroup realizing
$\Delta_k(L)$ has a basis that extends to one of $L$.  Its subtorus
is therefore essential, so $s_k(L)\le\Delta_k(L)$.

When $L\subseteq\Z^m$, the unit cubes
descend to a cell structure $K_L$.  We call such an $L$ an
\emph{integral lattice} and write $c_k(L)$ for the least number of
$k$-cells in an essential cellular cycle.  In dimension $m=2q$,
$c_q(L)$ is the distance appearing in Hastings's cubical conjecture.
Indeed, the two distances of the corresponding quantum code are
the least weights of nonzero homology and cohomology classes.
Cellular duality identifies the second minimum with the first on
the dual grid, which is a translate of the original grid.

For even $m=2q\ge 2$ put, with both infima over full lattices,
\begin{equation}\label{eq:infima}
 f_m=\inf_{L\subset\R^m}\frac{s_q(L)}{\Delta_q(L)},\qquad
 a_m=\inf_{L\subseteq\Z^m}\frac{c_q(L)}{\Delta_q(L)}.
\end{equation}
The geometric conjecture asserts that $f_m\ge c^m$ for some absolute
$c>0$ and every even $m\ge2$.  The cubical conjecture asserts the
same bound for $a_m$.  Throughout, the bases of exponential lower
bounds may differ between statements.

\begin{mainthm}\label{thm:equivalence}
For every $m=2q\ge2$, put $\mu_q=\Gamma(q+1)/\Gamma(1+q/2)^2$.
Then
\[
 f_m\le a_m\le \mu_q f_m\le\sqrt{\binom{2q}{q}}\,f_m\le 2^q f_m.
\]
In particular, Hastings's cubical and geometric conjectures are
equivalent.
\end{mainthm}

Hastings observed that the geometric conjecture implies the
cubical one \cite[p.~25:9]{Hastings}.  For the converse the dependence on dimension is
essential.  A deformation estimate with a factor of order $m^{m/2}$
would lose the desired exponential scale.  We first average
over translates of the dual grid.  In each homology class the cubical
minimum equals the infimum of the sum of the coordinate projection
areas, counted with multiplicities
(Proposition~\ref{prop:transfer}).  Comparing this sum with Euclidean
area gives the binomial factor.  A second average, over rotations,
improves this factor to the mean projection volume $\mu_q$ of the
unit cube.  Rational approximation of the rotated lattice basis
then removes the integrality restriction.  The smallest $K$ such
that $c_q(L)\le K s_q(L)$ for every integral $L\subseteq\Z^{2q}$
is the maximum volume of a $q$-dimensional orthogonal projection of
the unit cube.  Its $q$th root tends to $2$ (Proposition~\ref{prop:sharp}).

\subsection{A finite algebraic criterion}
Let $N=2d$ with $d\ge1$ and let $P\ge2$ be a power of two.  For a matrix
$M\in\operatorname{Mat}_d(\Z/P\Z)$ satisfying $M\equiv I_d\bmod 2$,
define the graph lattice
\[
 \Lambda_M=\{(x,y)\in\Z^d\times\Z^d\mid y\equiv Mx\pmod P\}.
\]
This is the graph construction used by Hastings with a prime
modulus \cite[pp.~25:6--25:7]{Hastings}, here with a power of two.
Call a $d$-cycle on $T_{\Lambda_M}$ \emph{marked} if its projection
$(x,y)\mapsto x\bmod\Z^d$ has degree one modulo two.  For a
cubical cycle this means that the number of all-horizontal $d$-cells
is odd.  We describe the marked cubical cycles by chain
isomorphisms.

Let $G=(\Z/P\Z)^d$, let $R=\F[G]$, and write $T^v$ for the basis
element indexed by $v\in G$.  Thus $T^uT^v=T^{u+v}$.
The vertices of the cubulation are labeled by $y-Mx\in G$.
Horizontal and vertical unit steps add $-Me_i$ and $e_i$,
respectively, to this label.  These two families of translations
determine the differentials below.

For $a=(a_1,\ldots,a_d)\in R^d$ let $K_R(a)$ be the Koszul complex
with degree-$j$ module $\bigwedge^j R^d$ and differential
$\sum_i a_i\iota_i$, where $\iota_i$ deletes $e_i$ from a basis
wedge and gives zero if $e_i$ is absent.  Consider the pair
\begin{equation}\label{eq:complexes}
 X_M=K_R\bigl((1+T^{-Me_i})_{i=1}^d\bigr),\qquad
 Y=K_R\bigl((1+T^{e_i})_{i=1}^d\bigr).
\end{equation}
Use the standard exterior bases in each degree.  The weight
$\wt(F)$ of a chain map $F\colon X_M\to Y$ is the sum, over all
degrees and all matrix entries, of the number of nonzero coefficients
in the group basis $(T^v)_{v\in G}$.  Set
\begin{equation}\label{eq:weight}
 W(M,P)=\min_{F\colon X_M\xrightarrow{\sim}Y}\wt(F),\qquad
 b_N(P)=\min_{M\equiv I_d\bmod 2}
               \frac{W(M,P)}{\Delta_d(\Lambda_M)}.
\end{equation}
The first minimum runs over all degreewise invertible $R$-linear
chain maps.  We require neither multiplicativity nor a normalization
in degree zero.  In Section~\ref{sec:algebra} we show that the
minimum exists and that $W(M,P)$ is the least size of a marked
cubical cycle.  The second minimum runs over matrices modulo $P$.

\begin{mainthm}\label{thm:reduction}
Fix an integer $C\ge10^6$.  For every even $m=2q\ge 2$,
set $N=3m=2d$ and $P_N=2^{2\lceil C\log_2 N\rceil}$.
Then
\begin{equation}\label{eq:reduction}
       f_N\le a_N\le b_N(P_N)\le \frac{N}{N-1}\,\mu_q f_m\le 2^q f_m .
\end{equation}
Each of Hastings's conjectures is equivalent to the bound
$b_N(P_N)\ge c^N$ for some absolute $c>0$ and all positive
multiples $N$ of six.  Such a bound gives $f_m\ge(c^3/\sqrt2)^m$.
\end{mainthm}

We have not optimized $C$.  Fixing $C=10^6$ gives a concrete open
question.  Does there exist an absolute $c>0$ such that
\begin{equation}\label{eq:target}
       \wt(F)\ge c^N\Delta_d(\Lambda_M)
\end{equation}
for every positive multiple $N=2d$ of six, every $M$ modulo $P_N$
with $M\equiv I_d\bmod 2$, and every $R$-linear chain isomorphism
$F\colon X_M\to Y$?

Only one modulus is needed in each dimension, and it satisfies
$N^{2C}\le P_N<4N^{2C}$.  Even the normalizing factor in
\eqref{eq:target} has a finite description in terms of integer
matrices (Lemma~\ref{lem:height}).  The group has $P_N^d$ elements,
so the polynomial bound on the modulus gives no comparable bound
on the size of the complexes.

\subsection{Proof strategy and related work}
Every marked cycle is essential, so $f_N\le a_N\le b_N(P)$.
The difficulty is the upper bound in \eqref{eq:reduction}.
Even for a diagonal matrix $M$ the marked minimum can exceed
$c_d(\Lambda_M)$ by a factor of at least $(P/8)^d$ (Example~\ref{ex:marking}).

We must therefore arrange that horizontal projection detects the
small cycle we transport to a graph lattice.  We use three facts.
\begin{enumerate}
\item One can choose a lattice attaining $f_m$ with
$\lambda_m/\lambda_1\le(q+1)^2$.  We maximize the normalized
minimum covolume subject to an upper bound on the systolic ratio.
Varying the maximizing lattice gives the required control of its
successive minima (Section~\ref{sec:shape}).
\item Start with a small essential cycle and rotate the lattice and
cycle together to control coordinate area.  After scaling to
covolume one, adjoin $m$ short and $m$ long orthogonal circles.
The enlarged lattice admits a basis whose matrix and inverse have
polynomially bounded norms.  Taking the product with the short torus
and a point of the long torus preserves the bound on coordinate
area relative to minimum covolume (Section~\ref{sec:stabilization}).
\item Choose a nonzero homology coefficient of the product cycle
in this stabilized basis.  We approximate the lattice, up to scale,
by a graph lattice with the specified modulus.  The approximation
controls metric distortion and realizes the chosen coefficient
as the degree of horizontal projection (Section~\ref{sec:approximation}).
\end{enumerate}
We then apply the classwise transfer once, in dimension $N$.
The short axes are coordinate directions, so the factor $\mu_q$
from the rotation in dimension $m$ suffices throughout
(Section~\ref{sec:conclusion}).

Our transfer uses White's dual cell formula \cite{White}.
Goldman and Merlet \cite{GM} obtained the binomial factor and a
fixed-mesh upper bound for the mean deformed mass in Euclidean
space.  We prove a classwise identity on the quotient torus at unit
mesh.  On the algebraic side, abelian group
algebras and Koszul complexes already describe broad families of
quantum codes \cite{Lin,MGK}.  Here the horizontal degree condition
turns the optimization over cycles into a minimum over chain
isomorphisms.

The graph lattices also lead to an approximation problem with
prescribed Smith normal form $\diag(I_d,P I_d)$.  In fixed dimension
Nilsson \cite[Lemma~14]{Nilsson} obtained a qualitative approximation
by applying the equidistribution theorem of Eskin and Oh
\cite[Theorem~1.2]{EO}.  Gao \cite[Theorem~3 and Proposition~4]{Gao} gave quantitative
bounds with dimension-dependent constants.  We need the modulus to
be polynomially bounded as the dimension grows, with a specified
reduction modulo two.  Section~\ref{sec:approximation} obtains both
properties by rounding a bounded number of block shears.

\section{Cubical representatives of a prescribed class}\label{sec:transfer}

We work in every degree $1\leq k\leq m$.  The quantity that controls the
number of cubes is the sum of the areas of the coordinate projections,
counted with multiplicity.  We use the dual cell construction of
White~\cite[Proposition~2.2]{White}.  For the Euclidean estimates by
coordinate slicing, see Goldman and Merlet~\cite[Theorem~A.4 and the proof
of Proposition~E.4]{GM}.  We give a direct argument on the torus to keep
track of the homology class and the normalization of the average.

We identify $H_k(T_L,\F)$ with $\bigwedge^k(L/2L)$ throughout.
A basis of $L$ exhibits the torus as a product of circles.
The corresponding coordinate subtori give the exterior basis by
the K\"unneth formula.  Since cup products of the coordinate classes
in degree one give its dual basis, homomorphisms of tori act on
homology by the exterior powers of their maps in degree one.

\subsection{Polyhedral cycles}
By a polyhedral chain on $T_L$ we mean a finite $\F$-linear combination
of singular simplices $\sigma$ admitting affine lifts
$\widetilde{\sigma}$ to $\R^m$.  We use the parameter simplex
$\Sigma^k=\{0\leq x_1\leq\cdots\leq x_k\leq1\}$, with its vertices
in coordinatewise increasing order.  For a $k$-simplex put
\[
 v_\sigma=\partial_1\widetilde{\sigma}\wedge\cdots\wedge
           \partial_k\widetilde{\sigma},
 \qquad
 v_{\sigma,I}=\det D(\pi_I\widetilde{\sigma}),
\]
where $\pi_I$ projects onto the coordinates in the $k$-element set $I$
in increasing order.  These expressions are independent of the lift.
For a chain $Z$ define
\[
 \mathbf M(Z)=\sum_{\sigma\in Z}\int_{\Sigma^k}\norm{v_\sigma}\,dx,
 \qquad
 \mathcal A(Z)=\sum_{\sigma\in Z}\int_{\Sigma^k}
                         \sum_{|I|=k}|v_{\sigma,I}|\,dx .
\]
The sums run over the simplices with coefficient one.  In particular,
overlaps are counted parametrically.  On a nondegenerate simplex the
integrand for $\mathcal A$ relative to Euclidean area is $\sum_I|\xi_I|$, where
$\xi=v_\sigma/\norm{v_\sigma}$ is the unit tangent $k$-vector.  Degenerate
simplices contribute zero.  Since the $v_{\sigma,I}$ are the coordinates
of $v_\sigma$ in an orthonormal basis,
\begin{equation}\label{eq:coordinate-area}
 \mathbf M(Z)\leq \mathcal A(Z)\leq\sqrt{\binom{m}{k}}\,\mathbf M(Z).
\end{equation}

For $h\in H_k(T_L,\F)$ let $s_k(L,h)$ be the infimum of $\mathbf M(Z)$
over polyhedral cycles representing $h$.  Allowing all finite smooth
singular cycles and using the same volume formula leaves this infimum
unchanged.  Since affine simplices are smooth, it suffices to approximate
a smooth cycle in its class with arbitrarily small increase in volume.

Cut the unit cube into cubes of side $1/r$ and triangulate each by
ordering the coordinates measured from its lower vertex.  The ordered
simplex $\Sigma^k$ is a union of simplices of this triangulation.
Its facets are given by fixing an extreme coordinate at
$0$ or $1$ or by equating two successive coordinates.  Deleting the
fixed or repeated coordinate gives exactly the same subdivision in
one lower dimension, including the order on the vertices of each
small simplex.  Thus this subdivision commutes with the singular
boundary.  It induces the identity on homology by the usual subdivision
homotopy, obtained inductively by coning in the parameter simplex.

Lift each smooth simplex and interpolate its values affinely at the
vertices of the subdivision.  On paired faces the lifts differ by a
constant in $L$, so the interpolants and the straight homotopies to
them agree there after projection.  The prism formula therefore gives
a homologous polyhedral cycle.  The small simplices are, up to
translation and coordinate permutation, copies of $r^{-1}\Sigma^k$.
On each such simplex the derivative of the interpolant differs from
the derivative of the lift by at most a constant depending only on $k$
times the oscillation of that derivative there.  This follows by taking
difference quotients along the successive edges, which run in all $k$
coordinate directions.  The error tends uniformly to zero by continuity.
Hence the sum of the interpolated volumes before any cancellations tends
to the original volume, as required.

\begin{remark}\label{rem:currents}
In dimension $m=2q$ the classwise infimum in degree $q$ also agrees
with the infima over integral current cycles modulo two and over smooth
embedded closed submanifolds, allowing disconnected representatives.
Indeed, integration sends a smooth singular cycle to an integral
cycle modulo two in the same class, with mass at most the parametric
volume sum \cite[\S\S7--8]{Federer}.  Conversely, Caldini's approximation
theorem \cite[Theorem~1.1]{Caldini} gives a homologous embedded
representative with arbitrarily small excess volume.  The exceptional
skeleton in that theorem is empty here, since the dimension and
codimension are equal.  Smoothly triangulating the representative
gives a smooth singular cycle of the same volume.  The arguments
below use only the polyhedral description.
\end{remark}

\subsection{Transfer on an integral torus}
Suppose $L\subseteq\Z^m$.  Write $c_k(L,h)$ for the minimum number of
cells of a cubical cycle representing $h$ in $K_L$.

\begin{proposition}\label{prop:transfer}
For every $h\in H_k(T_L,\F)$ one has
\[
 s_k(L,h)\leq c_k(L,h)
   =\min_{[Z]=h} \mathcal A(Z)
   \leq \sqrt{\binom{m}{k}}\,s_k(L,h),
\]
where the minimum runs over polyhedral cycles.  In particular, every
such $Z$ has a cubical representative of its class with at most
$\mathcal A(Z)$ cells.
\end{proposition}

\begin{proof}
Triangulate the unit cubes upstairs by ordering the free coordinates
relative to their lower endpoints.  This is compatible with faces and
integer translations.  In the quotient we use the full parameter cube
of each cell and count every occurrence of a face in its boundary, even
when two faces project to the same cell.  The triangulation thus gives
a map from cellular to singular chains inducing the usual homology
identification, since each subdivided cell represents its relative
fundamental class modulo the lower skeleton.  Each $k$-cell contributes
one to both $\mathbf M$ and $\mathcal A$.  In particular $\inf_{[Z]=h} \mathcal A(Z)\leq
c_k(L,h)$.  We prove the converse by counting intersections
with dual cells.  Parity will recover the prescribed class, while
the unreduced counts will bound its cost.

Translate the grid by $(1/2,\ldots,1/2)$ to obtain the dual grid.
The dual $Q^*$ of a cell $Q$ has the same center and the complementary
free coordinates.  This correspondence descends to cell orbits.
For a $(k-1)$-cell $E$ and a $k$-cell $Q$ the incidence numbers satisfy
\[
 [\partial Q:E]=[\partial E^*:Q^*].
\]
Indeed, upstairs duality reverses each face incidence.  Taking $L$-orbits
of incident pairs counts the occurrences on each side, since no
nonzero translation stabilizes a bounded cube.

We recall a description of the intersection pairing on $T=T_L$.
For cycles $U,V$ of complementary dimensions write
\[
 b([U],[V]) [T]=\delta_*([U]\times[V]),
 \qquad \delta(x,y)=y-x .
\]
This pairing is perfect.  In the bases of coordinate subtori given by
any lattice basis of $L$, complementary index sets give degree one
modulo two, and all other pairs map into proper subtori.  The pairing
can be computed by counting preimages of a point under $\delta$ on
the products of the parameter domains, provided all preimages are
interior and regular.  Indeed, passage to local homology at the point
and excision give one contribution modulo two from each preimage.
This uses the relative fundamental class of each product, so a point
on an internal face of a triangulation of that product is counted
just once.

Fix a polyhedral cycle $Z$ representing $h$.  For $u\in T$ let $n_Q(u)$
count the intersections of $Z+u$ with $Q^*$ before reduction modulo two.
Equivalently, count the solutions of $y-\sigma(x)=u$ on the products
of the parameter simplices of $Z$ with the parameter cube of $Q^*$,
writing $y$ for the image of the cube parameter.  For almost every $u$
these solutions are finite, interior and regular simultaneously for
all $Q$.  The exceptional values lie in the images of product boundaries
and of products on which the affine difference map has deficient rank,
all of measure zero.  Set the counts to zero on this exceptional
set.  For regular $u$ put
\[
 z_u=\sum_Q (n_Q(u)\bmod 2)\,Q.
\]
For every dual cellular $(m-k)$-cycle $V=\sum_Q a_Q Q^*$ the counting
formula gives
\[
 \sum_Q a_Q (n_Q(u)\bmod 2)=b(h,[V]).
\]
Taking $V=\partial E^*$ shows by the incidence identity that the
coefficient of $E$ in $\partial z_u$ vanishes.  Now $z_u$ is a cycle,
and we can compute $b([z_u],[V])$ at the value $0$ of $\delta$.
Upstairs, a primal $k$-cell and a dual $(m-k)$-cell can meet only if
their free coordinates are complementary.  Otherwise some coordinate
is fixed at an integer on one and at a half-integer on the other.
In the complementary case a meeting forces their centers to coincide,
giving a single transverse intersection.  With a lift of the primal
parameter cube fixed, just one lifted dual cell meets it.  Thus the
same count holds in the quotient, and $b([z_u],[V])$ is the sum above.
The dual cellular cycles represent all complementary classes, so
$[z_u]=h$.

It remains to average the count.  Use Euclidean volume $du$ on $T$,
of total mass $D=\vol(T)=[\Z^m:L]$.  If $Q$ has free coordinates $I$, the
absolute Jacobian of the lifted difference map on
$\Sigma^k\times[0,1]^{m-k}$ is $|v_{\sigma,I}|$, by expansion along
the coordinate columns of $Q^*$.  Consequently
\[
 \int_T n_Q(u)\,du
   =\sum_{\sigma\in Z}\int_{\Sigma^k}|v_{\sigma,I}|\,dx .
\]
For a nonsingular affine map this is ordinary change of variables,
partitioning its image among translates of a fundamental domain of
$L$ and counting overlaps after projection.  A singular map contributes
zero on both sides.  There are exactly $D$ cells $Q$ for each $I$,
indexed by their lower vertices modulo $L$.  Hence
\[
 c_k(L,h)\leq \frac1D\int_T |\supp z_u|\,du
          \leq \frac1D\sum_Q\int_T n_Q(u)\,du=\mathcal A(Z).
\]
Taking infima and applying \eqref{eq:coordinate-area} gives the
claimed comparisons.  Triangulating a minimizing cubical cycle
attains the minimum of $\mathcal A$.
\end{proof}

\subsection{Rotation and approximation of the period lattice}

The comparison of the two infima allows us to choose the coordinate
frame before approximating the lattice.  The mean projection volume
of a cube determines the resulting factor.

For a $k$-plane $E\subset\R^m$ let
\[
   p(E)=\vol_k\bigl(\pr_E[0,1]^m\bigr),
\]
where $\pr_E$ is orthogonal projection.  If $\xi$ is a unit simple
$k$-vector spanning $E$, the projection formula for the cube gives
\begin{equation}\label{eq:shadow}
   p(E)=\sum_{|I|=k}|\xi_I|.
\end{equation}
Indeed, in an orthonormal basis of $E$ the projected cube is a
sum of segments generated by the rows of an orthonormal $m\times k$
frame.  Its volume is the sum of the absolute values of the maximal
minors of that frame \cite[\S3]{CF}.

\begin{lemma}\label{lem:mean}
Let $Z$ be a polyhedral $q$-chain on $T_L$ with $m=2q$.  For a Haar
random rotation $U$ of $\R^m$ one has
\[
 \mathbb E_U\,\mathcal A(U_*Z)=\mu_q\,\mathbf M(Z),\qquad
 \mu_q=\frac{\Gamma(q+1)}{\Gamma(1+q/2)^2}.
\]
Here $U_*Z$ is a chain on $T_{UL}$.
\end{lemma}

\begin{proof}
On each nondegenerate simplex with tangent plane $E$, the ratio of
coordinate area to Euclidean area after rotation is $p(UE)$ by
\eqref{eq:shadow}.  Write $\omega_j$ for the volume of the Euclidean
unit ball in dimension $j$.  Kubota's formula and the fact that the
$q$th intrinsic volume of $[0,1]^{2q}$ is $\binom{2q}{q}$ give
\[
  \mathbb E_U\,p(UE)
     =\frac{\omega_q^2}{\omega_{2q}}
     =\frac{\Gamma(q+1)}{\Gamma(1+q/2)^2}
\]
(see \cite{LMNPT}).  Summing over the simplices proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:equivalence}]
Triangulating cubical cycles gives $f_m\le a_m$.  For the reverse
comparison take an essential polyhedral $q$-cycle $Z$ on an arbitrary
flat torus $T_L$.  By Lemma~\ref{lem:mean} we may rotate $Z$ and $L$
together so that $\mathcal A(Z)\le\mu_q\mathbf M(Z)$.

Write $L=B\Z^m$ in this frame, choose nonsingular rational matrices
$B_j\to B$, and let $r_j$ be positive integers clearing their
denominators.  Put $S_j=B_jB^{-1}$.  The map $r_jS_j$ induces an
isomorphism to the torus of the integral lattice $L_j=r_jB_j\Z^m$.
Proposition~\ref{prop:transfer} applied to the transported cycle
and the inverse map applied to rank-$q$ sublattices give
\[
 \begin{aligned}
 c_q(L_j)&\le r_j^q\mathcal A((S_j)_*Z),\\
 \Delta_q(L_j)&\ge r_j^q\norm{S_j^{-1}}^{-q}\Delta_q(L).
 \end{aligned}
\]
The scale cancels.  Since $S_j\to I$, continuity of the finitely
many minors defining coordinate area gives
\[
 a_m\le\limsup_{j\to\infty}\frac{c_q(L_j)}{\Delta_q(L_j)}
 \le\frac{\mathcal A(Z)}{\Delta_q(L)}
 \le\mu_q\frac{\mathbf M(Z)}{\Delta_q(L)} .
\]
Taking infima over the cycle and the lattice proves $a_m\le\mu_q f_m$.
Finally, $\mu_q\le\sqrt{\binom{2q}{q}}\le2^q$ by
\eqref{eq:shadow} and Cauchy--Schwarz.  Thus a cubical lower bound
with base $c$ gives a geometric lower bound with base $c/\sqrt2$.
\end{proof}

\subsection{The optimal uniform comparison over integral tori}

We now require the two systoles to be evaluated on the same torus.
The maximum projection volume replaces the mean in this comparison.

\begin{proposition}\label{prop:sharp}
For $1\le k\le m$ one has
\[
  \sup_{L\subseteq\Z^m}\frac{c_k(L)}{s_k(L)}
      =\max_{\dim E=k}p(E)=:\kappa_{m,k},
\]
where the supremum is over full lattices.  In particular,
$\lim_{q\to\infty}\kappa_{2q,q}^{1/q}=2$.
\end{proposition}

\begin{proof}
By \eqref{eq:shadow} every polyhedral $k$-cycle $Z$ satisfies
$\mathcal A(Z)\le\kappa_{m,k}\mathbf M(Z)$.
Proposition~\ref{prop:transfer} gives the upper bound.

For the converse take a rational plane $E$ and an integral matrix
$B$ whose $k$ columns form a real basis of $E$.  Complete it to
a nonsingular integral matrix $U=(B\ C)$.  Write $B_I$ for the
submatrix of $B$ on rows $I$, and put
\[
  V=\sqrt{\det(B^{\mathsf T}B)},\qquad
  H=\sum_{|I|=k}|\det B_I|.
\]
Choose a positive integer $\ell$ divisible by every nonzero $|\det B_I|$
and consider
\[
  L_\ell=B\Z^k+\ell C\Z^{m-k}.
\]
Let $h$ be the class of $E/B\Z^k$ in $T_{L_\ell}$.  This subtorus
has mass $V$ and coordinate area $H$.  If $\det B_I\ne0$, then
$\ell\Z^k\subseteq B_I\Z^k$ by the adjugate formula.  Thus
$\pi_I L_\ell=B_I\Z^k$, and projection to $\R^k/B_I\Z^k$
restricts to an isomorphism on the subtorus.  Even if $\det B_I$
is even, every representative $Z$ of $h$ covers almost every point
of this target an odd number of times.  Its $I$-projection area
is therefore at least $|\det B_I|$.  Summing gives $\mathcal A(Z)\ge H$.
The Euclidean norm of the vector of projection areas is at most
$\mathbf M(Z)$ by the triangle inequality, so
$\mathbf M(Z)\ge(\sum_I|\det B_I|^2)^{1/2}=V$ as well.

Every other nonzero class has a nonzero coefficient at an index
set $J$ using $r\ge1$ of the last $m-k$ basis vectors of
$(B\ \ell C)$.  The map $\pi_J U^{-1}$ sends this class to the
fundamental class of the rectangular torus with period lattice
$\pi_J(\Z^k\oplus\ell\Z^{m-k})$.  Its volume is $\ell^r$.  By
degree, every representative of the class has mass at least
$\ell^r/\norm{\bigwedge^k U^{-1}}$.
Choose $\ell$ so large that this exceeds $H\ge V$.
Proposition~\ref{prop:transfer} now gives
\[
  s_k(L_\ell)=V,\qquad c_k(L_\ell)=H .
\]
The ratio $H/V$ equals $p(E)$ by \eqref{eq:shadow}.  Density of the
rational planes and continuity of $p$ prove equality.

Finally, the mean and maximum satisfy
\[
  \mu_q\le \kappa_{2q,q}\le\sqrt{\binom{2q}{q}}.
\]
Since $\mu_q\sim 2^q\sqrt{2/(\pi q)}$ by Stirling's formula, taking
$q$th roots proves the limit.
\end{proof}

This determines the exponential rate of the uniform comparison on
individual tori.  The construction gives no corresponding lower bound
on the ratio $a_m/f_m$ of the two infima in \eqref{eq:infima}.

\section{Marked cycles and chain isomorphisms}\label{sec:algebra}

Fix $N=2d$ and a power of two $P\ge2$.  We use the notation of
\eqref{eq:complexes} and \eqref{eq:weight}, with $M\equiv I_d\bmod 2$.
The quotient map
\[
 \pi\colon T_{\Lambda_M}\longrightarrow(\R/\Z)^d,\qquad
 (x,y)\longmapsto x\bmod\Z^d
\]
takes each all-horizontal $d$-cell once over the open top cell of
the target.  Every other $d$-cell maps into its lower skeleton.
Thus for a cubical $d$-cycle $z$ the condition
$\pi_*[z]\ne0$ is equivalent to having an odd number of
all-horizontal cells.

\begin{proposition}\label{prop:dictionary}
The marked cubical $d$-cycles on $T_{\Lambda_M}$ correspond bijectively
to the $R$-linear chain isomorphisms $X_M\to Y$.  The number of cells
in a cycle equals the total weight of the corresponding isomorphism.
\end{proposition}

\begin{proof}
Identify the vertices with $G$ by $(x,y)\mapsto y-Mx\bmod P$.
A unit step in the $i$th horizontal direction changes this label by
$-Me_i$, and a step in the $j$th vertical direction changes it by $e_j$.
With $T^u$ acting by translation of labels by $u$, the full
cubical chain complex is $X_M\otimes_R Y$.  This is a weight-two
instance of the abelian multi-cycle construction \cite{Lin} in
its Koszul formulation \cite[Proposition~VI.2]{MGK}.
Pairing a horizontal wedge with its complement to form a top wedge
identifies $(X_M)_{d-k}$ with the $R$-dual of $(X_M)_k$.  This is
why the missing horizontal directions index the columns in the
following correspondence.

Write $[d]=\{1,\ldots,d\}$.  Encode a $d$-cell by a triple
\[
 (v,J,S),\qquad v\in G,\qquad J,S\subseteq[d],\qquad |J|=|S|.
\]
Here $v$ labels its lower vertex, $J$ records the vertical directions
present, and $S$ records the horizontal directions \emph{absent}.
For a cubical $d$-chain $z$ form the matrices
\[
  (F_k)_{J,S}=\sum_{v\in G} z(v,J,S)\,T^v,\qquad |J|=|S|=k.
\]
This is a weight-preserving bijection between $d$-chains and families
of degree-preserving $R$-linear maps from $X_M$ to $Y$.

A $(d-1)$-cell with vertical set $J$ and missing horizontal set $S$
has $|J|=k-1$ and $|S|=k$ for some $1\le k\le d$.
Collect its boundary coefficients over all vertices in one element
of $R$.  The contribution from deleting a vertical direction and
the contribution from deleting a horizontal direction sum to
\[
 \sum_{j\notin J}(1+T^{e_j})(F_k)_{J\cup\{j\},S}
 +\sum_{i\in S}(1+T^{-Me_i})(F_{k-1})_{J,S\setminus\{i\}} .
\]
Each binomial accounts for the two opposite faces.  Thus the cycle
condition is exactly $d_YF_k=F_{k-1}d_{X_M}$ in characteristic two.
Writing $\varepsilon\colon R\to\F$ for the augmentation
$\sum_v a_v T^v\mapsto\sum_v a_v$, the marking says
$\varepsilon(F_0)=1$.

It remains to prove invertibility.  With $x_i=1+T^{e_i}$ we have
\[
 R=\F[x_1,\ldots,x_d]/(x_1^P,\ldots,x_d^P).
\]
Indeed, the displayed relations follow by Frobenius, the $x_i$
generate the algebra, and both sides have dimension $P^d$ over $\F$.

For $I=\ker\varepsilon=(x_1,\ldots,x_d)$ we have $I^{d(P-1)+1}=0$,
and the images of the $x_i$ form a basis of $I/I^2$.  Modulo
$I^2$ we have
\[
 1+T^{-Me_i}\equiv\sum_j M_{ji}x_j\equiv x_i .
\]
In particular the two differentials have the same linear part.
Comparing coefficients of $x_i$ in the chain equations modulo $I^2$
gives, with bars denoting reduction modulo $I$,
\[
 \iota_i\overline F_k=\overline F_{k-1}\iota_i
 \qquad(1\le i\le d).
\]
The contractions are jointly injective in positive degree, since
any wedge coefficient can be read off after deleting one of its
indices.  Induction from degree zero now gives
$\overline F_k=\varepsilon(F_0)\id$ for every chain map and every
$k$.  In the marked case $\overline F_k=\id$.  The difference
$F_k-\id$ is a matrix over a nilpotent ideal, hence is nilpotent.
Each $F_k$ is therefore invertible.  Conversely, a chain
isomorphism is multiplication by a unit in degree zero, and every
unit has augmentation one.
\end{proof}

For any integral lift $\widetilde M$ of $M$, the map
$x\mapsto (x,\widetilde M x)$ induces a section of $\pi$.
Its fundamental class is marked, so Proposition~\ref{prop:transfer}
gives a marked cubical cycle.  By Proposition~\ref{prop:dictionary},
\begin{equation}\label{eq:marked-min}
  W(M,P)=\min_{\pi_*h\ne0}c_d(\Lambda_M,h).
\end{equation}
The marking in \eqref{eq:marked-min} restricts only the numerator of
$W(M,P)/\Delta_d(\Lambda_M)$.  The denominator is minimized over all
rank-$d$ subgroups of $\Lambda_M$.

\begin{remark}
The feasible maps are cut out by the linear chain equations and
the single affine constraint $\varepsilon(F_0)=1$ over $\F$.
The truncated polynomial presentation proves invertibility, but
the weight counts coefficients in the group basis.
For example, all diagonal entries of $F_k$ have augmentation one, so
$\wt(F)\ge\sum_k\binom dk=2^d$.  For $M=I_d$ this is attained by the
map sending the wedge indexed by $S$ to itself multiplied by
$T^{-\sum_{i\in S}e_i}$.  Indeed
$1+T^{-e_i}=T^{-e_i}(1+T^{e_i})$.
\end{remark}

\begin{example}\label{ex:marking}
Take $P\ge16$, put $s=P/2$, and let $M=(s-1)I_d$.  Then
\[
    W(M,P)=s^d,\qquad c_d(\Lambda_M)\le 4^d .
\]
To see the lower bound for the first quantity, consider
\[
  \psi\colon T_{\Lambda_M}\longrightarrow\R^d/s\Z^d,\qquad
  (x,y)\longmapsto x+y\bmod s\Z^d .
\]
A period $(u,(s-1)u+Pv)$ maps to $s(u+2v)$.
Identifying the target periods $se_i$ with $e_i$, the maps $\psi$
and $\pi$ agree on first homology modulo two and hence also in
degree $d$.  Give the target of $\psi$ its unit cubulation.
A $d$-cell using one direction from each coordinate pair covers
one top cell.  Every other $d$-cell maps to the lower skeleton.
The image of a marked cycle therefore contains all $s^d$ top
cells, giving the lower bound.

In each coordinate pair the period lattice has basis
$a=(1,s-1)$, $b=(0,P)$.  The product of unit-step paths of length $s$
representing $a$ in each pair is marked and costs at most $s^d$.
The period $2a-b=(2,-2)$ represents the nonzero class
of $b$ modulo two and has a path of length four.  The product of
these latter paths is essential by the K\"unneth formula.
Thus the marked minimum can exceed the unrestricted minimum by a
factor of at least $(P/8)^d$.
\end{example}

\begin{lemma}\label{lem:height}
The normalizing factor $\Delta_d(\Lambda_M)$ in
\eqref{eq:target} is the minimum of
\[
    \sqrt{\det(A^{\mathsf T}A+B^{\mathsf T}B)}
\]
over $A,B\in\operatorname{Mat}_d(\Z)$ with $B\equiv MA\bmod P$,
$\bigl(\begin{smallmatrix}A\\B\end{smallmatrix}\bigr)$ of rank $d$ over $\mathbb Q$, and all entries of absolute value at most
$dP^d$.
\end{lemma}

\begin{proof}
Without the entry bound this is the definition of
$\Delta_d(\Lambda_M)$, using the columns of $\bigl(\begin{smallmatrix}A\\B\end{smallmatrix}\bigr)$.
The choice $A=0$, $B=PI_d$ gives an upper bound $P^d$, so every
maximal minor of a minimizing matrix has absolute value at most
$P^d$ by Cauchy--Binet.  Choose $d$ rows with determinant of absolute
value $r>0$.  An integral unimodular column operation puts these rows
in column Hermite normal form with entries of absolute value at most
$r$.  It preserves the congruence and the absolute values of the
maximal minors.  By Cramer's rule each other row is a linear
combination of the selected rows with coefficients of absolute value
at most $P^d/r$.  Its entries are therefore bounded by $dP^d$.
\end{proof}

\section{An extremal lattice with controlled successive minima}\label{sec:shape}

We work with a Euclidean lattice $L$ of rank $n$ in its real span.
Its dual $L^*$ consists of the vectors pairing integrally with $L$.
Write $\lambda_i(L)$ for the least radius of a closed ball centered
at zero containing $i$ independent lattice vectors.  Write $\covol(L)$
for the volume of a fundamental domain and call $L$ unimodular if
this volume is one.  We take $\Delta_0=1$ and assign covolume one
to the zero lattice.

For $1\le k\le n$ consider the two scale-invariant quantities
\[
 \Phi_k(L)=\frac{s_k(L)}{\Delta_k(L)},\qquad
 \theta_k(L)=\frac{\Delta_k(L)}{\covol(L)^{k/n}} .
\]
The second is the square root of the Rankin invariant.  We will
use it as an auxiliary objective in minimizing the first.

\begin{proposition}\label{prop:shape}
For every $1\le k<n$, the infimum of $\Phi_k$ over lattices of
rank $n$ is positive and is attained by a lattice $L$ with
\[
  \lambda_n(L)\le (k+1)^2\lambda_1(L).
\]
In particular, we can choose such a lattice attaining $f_m$ for
$n=m=2q$ and $k=q$.
\end{proposition}

We need no assumption that a polyhedral cycle of least mass exists.
On each nonempty sublevel set of $\Phi_k$, we show that $\theta_k$
has a maximum.  By varying a maximizing lattice along a single
line, we obtain constraints on its minimum-covolume subgroups.
These constraints will give a uniform bound on its successive
minima after scaling.

\subsection{Compactness at positive Rankin invariant}

Fix a basis $b_1,\ldots,b_n$ of $L$ and its dual basis
$b_1^*,\ldots,b_n^*$.  The coordinate subtori indexed by $k$-element
sets $I\subset\{1,\ldots,n\}$ give a basis of $H_k(T_L,\F)$.
The coefficient of $[z]$ at $I$ is the mod-two degree of $z$ under
the map to $(\R/\Z)^k$ with coordinates $b_i^*$ for $i\in I$.
If this coefficient is nonzero, almost every target point is covered
an odd number of times.  Summing the projected volumes of the simplices
therefore gives
\begin{equation}\label{eq:shape-degree}
  1\le \mathbf M(z)\,\norm{\bigwedge_{i\in I} b_i^*}.
\end{equation}
In particular $s_k(L)>0$.  A subgroup realizing $\Delta_k(L)$ is
saturated, since passing to its saturation divides its covolume by
the index.  Its subtorus is essential, as a basis of the subgroup
extends to one of $L$.  Thus $\Phi_k(L)\le 1$, with equality for $k=n$
by the degree bound.

For an invertible linear map $S$ and $Q\in\{s_k,\Delta_k\}$ we have
\[
  \norm{\bigwedge^k S^{-1}}^{-1} Q(L)
  \le Q(SL)\le \norm{\bigwedge^k S} Q(L).
\]
Indeed $S$ induces an isomorphism of tori, and the exterior power
bounds the volume distortion on each simplex or lattice parallelepiped.
Applying the upper bound also to $S^{-1}$ gives the lower bound.
Consequently $\Phi_k$ and $\theta_k$ are continuous in a lattice
basis.  The same argument applied to independent vectors gives
continuity of the successive minima.

\begin{lemma}\label{lem:shape-compact}
Let $1\le k<n$ and $\delta>0$.  A sequence of rank-$n$ lattices with
$\theta_k(L)\ge\delta$ has, after similarities and choices of bases,
a subsequence whose basis matrices converge to a nonsingular matrix.
\end{lemma}

\begin{proof}
We use a Hermite--Korkine--Zolotarev reduced basis.  Choose a basis
of $L$ by successively taking a shortest nonzero vector in the
projection orthogonal to the previous vectors.  At each step the
chosen vector is primitive in the projected lattice, so a lift
extends the previous vectors to part of a lattice basis.  Subtract
integer combinations of the previous vectors from this lift, in
reverse order, to reduce its Gram--Schmidt coefficients to
$[-1/2,1/2]$.  In the resulting orthonormal frame the basis matrix is
\[
 (b_1,\ldots,b_n)=\diag(h_1,\ldots,h_n)U,
\]
where $h_i>0$ and $U$ is unit upper triangular with off-diagonal
entries of absolute value at most $1/2$.  Comparing the projections
of $b_i$ and $b_{i+1}$ off the first $i-1$ vectors gives
$h_i^2\le h_{i+1}^2+h_i^2/4$.  Thus
\begin{equation}\label{eq:shape-heights}
  h_{i+1}\ge(\sqrt3/2)h_i.
\end{equation}

Scale so that $h_1=\lambda_1(L)=1$.  The first $k$ vectors give
$\Delta_k(L)\le h_1\cdots h_k$.  It follows that
\[
 \delta^n\le\theta_k(L)^n
   \le\frac{(h_1\cdots h_k)^n}{(h_1\cdots h_n)^k}
   =\prod_{i\le k<j}\frac{h_i}{h_j}
   \le\frac{C_n}{h_n}.
\]
The pair $(1,n)$ contributes $1/h_n$, and every other factor
is bounded in terms of $n$ by \eqref{eq:shape-heights}.
Thus $h_n$ is bounded above.  Applying \eqref{eq:shape-heights}
from both ends bounds all the heights above and away from zero.
Since the triangular coefficients are bounded, the required
subsequence exists.
\end{proof}

\subsection{Minimal subgroups and dual periods}

\begin{proof}[Proof of Proposition~\ref{prop:shape}]
Given any lattice $L_0$ of rank $n$, maximize $\theta_k(L)$ subject
to $\Phi_k(L)\le\Phi_k(L_0)$.  We may also impose
$\theta_k(L)\ge\theta_k(L_0)>0$, so Lemma~\ref{lem:shape-compact}
and continuity give a maximizer $L$.  Scale it so that
$\lambda_1(L)=1$, and put $D=\Delta_k(L)$.

Call a rank-$k$ subgroup of covolume $D$ a contact.  The spans of the
contacts together span $\R^n$, and their common intersection is zero.
To prove these assertions, note that the lattice $\bigwedge^k L$ has
only finitely many elements of bounded norm.  Thus the nonminimal
subgroup covolumes are separated from $D$ by a positive gap.  Under a
linear map sufficiently close to the identity, only contacts can
become minimizers, by the two-sided distortion bounds.

If a line is perpendicular to every contact, contract along the line
by a factor $c<1$ close to one, fixing its orthogonal complement.
The new minimum is still $D$, and the systole cannot increase.
Hence $\Phi_k$ cannot increase, while $\theta_k$ increases by
a factor $c^{-k/n}$.  If a line lies in
every contact span, expand along it by a factor $c>1$ close to one.
The new minimum is $cD$, and the systole increases by at most a factor
$c$, the norm of the $k$th exterior power of this expansion.
Again $\Phi_k$ cannot increase, while $\theta_k$ increases by
a factor $c^{1-k/n}$.  These contradictions prove
both assertions.

We will use the following elementary identity.  If $\ell$ is a nonzero
integral linear form on a lattice $M$ and $\ell(M)=t\Z$ with $t>0$,
then
\begin{equation}\label{eq:shape-kernel}
  \covol(M\cap\ker\ell)=\frac{\norm{\ell}}{t}\covol(M),
\end{equation}
where the norm is taken on the span of $M$.  Indeed, a vector mapping
to $t$ completes a basis of the kernel to a basis of $M$, and its
height above the kernel is $t/\norm{\ell}$.  This includes rank one
with our rank-zero convention.

For any contact $F$ and any $v\in L$ outside its span, consider
$B=F+\Z v$ as a lattice in its $(k+1)$-dimensional span.  We claim
that
\begin{equation}\label{eq:contact-extension}
  \lambda_{k+1}(B)\le(k+1)\norm{v}.
\end{equation}
Indeed, $\covol(B)\le D\norm{v}$.  Each nonzero $y\in B^*$ cuts
out a rank-$k$ subgroup of $L$.  By \eqref{eq:shape-kernel},
\[
  D\le\covol(B\cap y^\perp)
    \le\norm{y}\covol(B)\le\norm{y}D\norm{v}.
\]
Thus $\lambda_1(B^*)\ge1/\norm{v}$.  Banaszczyk's transference
theorem \cite[Theorem~2.1]{Banaszczyk} gives
$\lambda_{k+1}(B)\lambda_1(B^*)\le k+1$, proving the claim.

Apply \eqref{eq:contact-extension} twice.  First take $v$ to be a
shortest nonzero vector of $L$.  Some contact span omits $v$,
so we obtain $k+1$ independent vectors of length at most $k+1$.
Next, for each contact $F$, at least one of these vectors lies
outside its span.  Using that vector in \eqref{eq:contact-extension}
shows that the span of $F$ is contained in the real span of the
lattice vectors of length at most $(k+1)^2$.  The contact spans
together span $\R^n$, so $\lambda_n(L)\le(k+1)^2\le n^2$.

We have therefore replaced $L_0$ by a lattice $L$ satisfying
\[
 \Phi_k(L)\le\Phi_k(L_0),\qquad 1=\lambda_1(L)\le\lambda_n(L)\le (k+1)^2.
\]
Apply this replacement to each term of a minimizing sequence for
$\Phi_k$.  Take reduced bases as in Lemma~\ref{lem:shape-compact}.
Each height $h_i$ is at most $(k+1)^2$, since $n$ independent vectors
of length at most $(k+1)^2$ project to a spanning set at every step.
The lower bound in \eqref{eq:shape-heights} again gives a nonsingular
limit along a subsequence.  By continuity this limit attains the
infimum and satisfies the same bound on the successive minima.
Positivity follows from \eqref{eq:shape-degree}.
\end{proof}

\section{Polynomial conditioning after stabilization}\label{sec:stabilization}

The rows of the inverse of a basis matrix form the basis dual to its
columns.  Finding a basis and a dual basis that are simultaneously
short is a classical problem in lattice reduction \cite{Seysen}.
For comparison, applying the distortion bound of Bennett, Dadush
and Stephens-Davidowitz \cite[Theorem~1]{BDS} to $\Z^n$ and $L$
gives a basis matrix $U$ of $L$ with
\[
  \norm{U}\norm{U^{-1}}
  \le n^{O(\log n)}\frac{\lambda_n(L)}{\lambda_1(L)}.
\]
We obtain a polynomial bound in dimension $3n$ by combining
independently chosen bases of $L$ and $L^*$ with two orthogonal
factors.  We choose the lengths of the new
axes so that the ratio of the middle-dimensional systole to the
minimum covolume does not increase.

\begin{proposition}\label{prop:stabilization}
Fix an integer $p\ge 1$.  Let $L\subset\R^n$ be unimodular, with $n\ge 2$
and $\lambda_n(L)\le n^p\lambda_1(L)$.  There exist $R\ge 1$ and
$B\in\mathrm{SL}_{3n}(\R)$ such that
\[
  \begin{aligned}
    B\Z^{3n}&=\widehat L:=L\oplus R^{-1}\Z^n\oplus R\Z^n,\\
    \max\{R,\norm{B},\norm{B^{-1}}\}&\le n^{22(p+2)}.
  \end{aligned}
\]
If $n=2r$, then
\[
  \Delta_{n+r}(\widehat L)=R^{-n}\Delta_r(L),\qquad
  s_{n+r}(\widehat L)\le R^{-n}s_r(L).
\]
In particular $\Phi_{n+r}(\widehat L)\le \Phi_r(L)$.
\end{proposition}

Throughout this section put $\beta=n^{p+2}\ge 8$.  We keep track of the
exponents to obtain a specific modulus in Theorem~\ref{thm:reduction}.

The main construction splits off $L$ from $\Z^{3n}$ by maps of
controlled norm.  To find a basis of the complementary lattice we
will need to compare $\norm{Vx}$ with $\norm{Px}$, where $V$
is a short dual basis matrix and $P$ is an integral change of
coordinates.  We can arrange this by a preliminary choice of orthonormal
frame.  An integral bidiagonal block can model a very small singular
value, and the determinant condition ensures that the blocks fit in
dimension $n$.

\begin{lemma}\label{lem:stabilization-spectrum}
Let $V$ be a real $n\times n$ matrix with $\lvert\det V\rvert=1$
and $\norm{V}\le\beta$.  There exist an orthogonal matrix $Q$ and
$P\in\mathrm{SL}_n(\Z)$ such that
\[
  \norm{VQP^{-1}}\le\beta,\qquad
  \norm{(VQP^{-1})^{-1}}\le\beta^7.
\]
\end{lemma}

\begin{proof}
Put $s=\beta^3$.  For each singular value $\sigma<s^{-1}$ of $V$,
counted with multiplicity, take a block
\[
  P_\ell=I_\ell+sN_\ell,\qquad
  \ell=1+\lfloor\log_s(1/\sigma)\rfloor,
\]
where $N_\ell$ has ones immediately above the diagonal and zeros
elsewhere.  Since the product of all singular values is one,
\[
  \sum_{\sigma<s^{-1}}\ell
  \le 2\sum_{\sigma<s^{-1}}\log_s(1/\sigma)
  \le 2\sum_{\sigma>1}\log_s\sigma
  \le 2n\log_s\beta=2n/3.
\]
Form $P$ by taking the direct sum of these blocks and filling the
remaining coordinates with an identity matrix.

The upper right entry of $P_\ell^{-1}$ has absolute value
$s^{\ell-1}$, and the geometric series for the inverse gives
$\norm{P_\ell^{-1}}\le 2s^{\ell-1}$.  Thus $P_\ell$
has least singular value $\tau$ satisfying
\[
  \sigma/2\le (2s^{\ell-1})^{-1}\le \tau
  \le s^{1-\ell}<s\sigma.
\]
On the span of the last $\ell-1$ coordinate vectors,
$N_\ell$ is an isometry.  The min--max principle and the triangle
inequality therefore place the other $\ell-1$ singular values of
$P_\ell$ in $[s-1,s+1]$.

Match each small $\sigma$ to the least singular value of its block.
Pair the remaining singular values of $V$ and $P$ arbitrarily.  They
lie in $[s^{-1},\beta]$ and $[1,s+1]$, respectively.  Thus every pair
satisfies
\[
  \sigma/\tau\le\beta,\qquad \tau/\sigma\le s(s+1)\le\beta^7.
\]
Let $Q$ carry each right singular vector of $P$ in an orthonormal
singular basis to the corresponding right singular vector of $V$.
Then $VQP^{-1}$ carries the corresponding left singular vectors of
$P$ to those of $V$ multiplied by the matched ratios $\sigma/\tau$.
\end{proof}

\begin{lemma}\label{lem:stabilization-splitting}
Let $L$ be unimodular.  Suppose the columns of $U$ form a basis of $L$
and the rows of $V$ form a basis of $L^*$, with
$\norm{U},\norm{V}\le\beta$.  Then $L\oplus\Z^{2n}$ has a basis
matrix whose norm and inverse norm are at most $\beta^{21}$.
\end{lemma}

\begin{proof}
Unimodularity gives $|\det V|=1$.  Take $Q,P$ as in
Lemma~\ref{lem:stabilization-spectrum}.  Apply the isometry
$Q^{\mathsf T}$ to $L$.  The new basis matrices are $Q^{\mathsf T}U$
and $VQ$.  Keeping the notation $U,V$ in the new frame gives
\[
  \norm{VP^{-1}}\le\beta,\qquad \norm{(VP^{-1})^{-1}}\le\beta^7.
\]
The coordinate change can be undone by an isometry at the end.

\smallskip
\noindent\emph{Splitting off $L$.}
Since $V$ maps $L$ bijectively onto $\Z^n$, we have
\[
  M=VU\in\mathrm{GL}_n(\Z),\qquad
  M^{-1}=U^{-1}V^{-1}.
\]
We have $\norm{M}\le\beta^2$ and require no bound on $\norm{M^{-1}}$.
Write brackets for entrywise rounding to nearest integers.  Set
\[
  A=[U^{-1}],\quad E=U^{-1}-A,\qquad
  D=[V^{-1}],\quad F=V^{-1}-D.
\]
The expansion $M^{-1}=AD+ED+U^{-1}F$ suggests rounding once more.
Put
\[
  H=[ED],\qquad J=ED-H,\qquad
  G=M^{-1}-AD-H=U^{-1}F+J.
\]
In particular $G$ is integral.  Each of $E,F,J$ has Frobenius norm
at most $n/2$, so its operator norm is at most $\beta$.  Define
\[
  T=\begin{pmatrix}UA&U&UG\end{pmatrix},\qquad
  S=\begin{pmatrix}DV\\ HV\\ V\end{pmatrix}.
\]
They map $\Z^{3n}$ into $L$ and $L$ into $\Z^{3n}$, respectively, and
\[
  TS=U(AD+H+G)V=UM^{-1}V=I.
\]
To estimate the block norms we use
\[
  \begin{aligned}
    UA&=I-UE, & UG&=F+UJ,\\
    DV&=I-FV, & HV&=E(DV)-JV.
  \end{aligned}
\]
Summing the bounds for the blocks gives
\[
  \begin{aligned}
    \norm{T}&\le 1+2\beta+2\beta^2\le 3\beta^2,\\
    \norm{S}&\le 1+2\beta+2\beta^2+\beta^3\le 2\beta^3.
  \end{aligned}
\]
With $K=\ker T\cap\Z^{3n}$, the maps
\[
  z\longmapsto (Tz,z-STz),\qquad (u,w)\longmapsto Su+w
\]
are mutually inverse isomorphisms between $\Z^{3n}$ and $L\oplus K$.
On their real spans the norms are at most $1+3\beta^2+6\beta^5$ and
$1+2\beta^3$, respectively, both at most $\beta^6$.

\smallskip
\noindent\emph{Coordinates on $K$.}
Every $w\in\ker T$ has a unique expression
\[
  w=(a,-Aa-Gc,c),\qquad a,c\in\R^n,
\]
and $w\in K$ exactly when $a,c\in\Z^n$.
We will use two sets of coordinates.  Integrality follows from
unimodular changes $(a,c)\mapsto(a',d)\mapsto(x,y)$.  To estimate
the metric distortion we use the intermediate real
coordinates $(b,c)$ and $(b,Va')$.

To measure the middle component, put $b=U^{-1}(a+Fc)$.  Then
\[
  Aa+Gc=b-Ea+Jc,\qquad a=Ub-Fc.
\]
The first identity gives $\norm{(b,c)}\le (2+2\beta)\norm{w}$.
Conversely, $\norm{a}\le 2\beta\norm{(b,c)}$, so the two identities give
\[
  \norm{w}\le (2+3\beta+2\beta^2)\norm{(b,c)}.
\]
Thus the change of coordinates $w\leftrightarrow(b,c)$ has norm at most $\beta^3$
in both directions.

Make the unimodular change of variables
\[
  a'=a-Dc,\qquad d=M^{-1}c.
\]
Since $D+F=V^{-1}$, we have
\[
  b=U^{-1}a'+d,\qquad c=Md=Mb-Va'.
\]
The change $(b,c)\leftrightarrow(b,Va')$ is the involution
$(b,c)\mapsto(b,Mb-c)$, of norm at most $1+\norm{M}\le\beta^3$.

Finally set $W=U^{-1}P^{-1}$ and make a second unimodular change
of variables
\[
  x=Pa',\qquad y=d+[W]x.
\]
In these variables
\[
  Va'=VP^{-1}x,\qquad b=y+(W-[W])x.
\]
Since $\norm{W-[W]}\le n/2\le\beta$, the map from $(x,y)$ to $(b,Va')$
has norm at most $1+2\beta$.  Solving first for $x$ and then for $y$
bounds the inverse norm by
\[
  1+(1+\beta)\norm{(VP^{-1})^{-1}}\le 1+(1+\beta)\beta^7\le\beta^9.
\]
Consequently $w\mapsto(x,y)$ identifies $K$ with $\Z^{2n}$, and its
norm and inverse norm on the real spans are at most
$\beta^3\cdot\beta^3\cdot\beta^9=\beta^{15}$.  Applying this map to the second
factor of $L\oplus K$ gives the desired basis, with both bounds at most
$\beta^6\cdot\beta^{15}=\beta^{21}$.
\end{proof}

We record the elementary formula
\begin{equation}\label{eq:split}
 \Delta_t(U\oplus V)=\min_{i+j=t}\Delta_i(U)\Delta_j(V)
\end{equation}
for orthogonal sums, with indices in the range of each factor.
Project any rank-$t$ subgroup onto $V$.  A basis of its kernel
followed by lifts of a basis of its image gives a basis of the
subgroup.  After projecting the lifts orthogonally off the span of
the kernel, their volume is at least that of their projections onto
$V$.  This gives one inequality, and product subgroups give the other.

\begin{proof}[Proof of Proposition~\ref{prop:stabilization}]
Hadamard's inequality gives $\lambda_n(L),\lambda_n(L^*)\ge 1$.
By Banaszczyk's transference theorem~\cite[Theorem~2.1]{Banaszczyk},
\[
  \lambda_n(L)\lambda_n(L^*)
  \le n^p\lambda_1(L)\lambda_n(L^*)\le n^{p+1}.
\]
Thus both last minima are at most $n^{p+1}$.

Choose bases of $L$ and $L^*$ as in the proof of
Lemma~\ref{lem:shape-compact}, lifting successive shortest projected
vectors and reducing the Gram--Schmidt coefficients to $[-1/2,1/2]$.
For a lattice with last minimum $\lambda$, each projected length is
at most $\lambda$, since $n$ independent vectors of length at most
$\lambda$ project to a spanning set.  Each basis vector thus has
squared length at most $(1+(n-1)/4)\lambda^2$.
Writing the first basis as columns of $U$ and the second as rows of
$V$, we obtain
\[
  R:=\max\{1,\norm{U},\norm{V}\}
  \le n\max\{\lambda_n(L),\lambda_n(L^*)\}\le\beta.
\]
Apply Lemma~\ref{lem:stabilization-splitting} and rescale the two
added factors by $R^{-1}$ and $R$.  This multiplies the norm and
inverse norm of the basis matrix by at most $R$, giving the bound
$R\beta^{21}\le\beta^{22}=n^{22(p+2)}$.  The new lattice is unimodular,
so changing the sign of a basis vector if necessary gives a basis
matrix of determinant one.

Suppose now that $n=2r$.  For $0\le i<n$ we have
\[
  R^{-1}\Delta_i(L)\le \Delta_{i+1}(L)\le R\Delta_i(L).
\]
For the upper bound, adjoin a column of $U$ outside the span of a
minimizing rank-$i$ sublattice.  For the lower bound, choose a row
$v$ of $V$ nonzero on a minimizing rank-$(i+1)$ sublattice
$\Gamma$.  A basis of $\Gamma\cap\ker v$ extends to a basis of
$\Gamma$ by lifting a generator of $v(\Gamma)\subseteq\Z$.
The lift has height at least $1/\norm{v}$ over $\ker v$, which
gives the lower bound.

Apply \eqref{eq:split} twice, using $\Delta_j(c\Z^n)=c^j$ for
$c>0$ since a nonzero integral wedge has norm at least one.
A term using $n-u$ short and $v$ long directions has value
\[
  R^{-n+u+v}\Delta_{r+u-v}(L)
    \ge R^{-n+u+v-|u-v|}\Delta_r(L)
    \ge R^{-n}\Delta_r(L).
\]
Equality holds for $u=v=0$.  Thus
$\Delta_{n+r}(\widehat L)=R^{-n}\Delta_r(L)$.

For an essential polyhedral $r$-cycle $z$ on $T_L$, take its
product $\widehat z$ with the fundamental cycle of the short torus
and a point of the long torus.  This cycle is essential by the
K\"unneth formula.  In the displayed orthogonal splitting, the
standard triangulation of the product gives
\begin{equation}\label{eq:product}
  \mathbf M(\widehat z)\le R^{-n}\mathbf M(z),\qquad
  \mathcal A(\widehat z)\le R^{-n}\mathcal A(z).
\end{equation}
Indeed, wedging a tangent vector of degree $r$ with the unit
$n$-vector of the short coordinate block preserves both its
Euclidean norm and the sum of its absolute coefficients.  Integrating
over the added factor contributes its volume $R^{-n}$, and any
cancellations only decrease the sums.  Taking the infimum of the
first inequality gives the desired systolic bound.
\end{proof}

\section{Marked approximation by dyadic graph lattices}\label{sec:approximation}

Let $N=2d$ with $d\ge1$.  We seek an integral basis $B$ of a
graph lattice that, after scaling, approximates a given real
basis $A$.  At the same time the projection onto the first $d$
coordinates must detect a prescribed coefficient in the exterior
basis determined by $A$.  Write $\pr_1$ for this projection, use a
bar for reduction modulo two, and identify $\bigwedge^d\F^d$ with
$\F$ by sending $e_1\wedge\cdots\wedge e_d$ to one.  Write $u_I$
for the coefficient of an exterior vector $u$ at the basis wedge
indexed by $I$.

\begin{proposition}\label{prop:approximation}
Let $p>0$, let $C\ge8\,000(p+3)$ be an integer and set
$t=2^{\lceil C\log_2 N\rceil}$ and $P=t^2$.
Suppose $A\in\mathrm{SL}_N(\R)$ satisfies
$\norm{A},\norm{A^{-1}}\le N^p$.  For each $d$-element subset $I$
of $\{1,\ldots,N\}$ there are a matrix $M$ modulo $P$ with
$\bar M=I_d$ and a basis matrix $B$ of $\Lambda_M$ such that
\[
  \norm{(B/t)A^{-1}-I_N}\le N^{-3},\qquad
  \bigl(\textstyle\bigwedge^d(\pr_1\bar B)\bigr)u=u_I
  \quad\text{for all }u\in\bigwedge^d\F^N.
\]
\end{proposition}

To obtain the second condition, we will arrange that the top $d$
rows of $B$ agree modulo two with the corresponding rows of a
permutation matrix carrying $I$ to the first $d$ indices.

\subsection{Factorization with norm bounds}
We use the block shears
\[
  U(X)=\begin{pmatrix}I&X\\0&I\end{pmatrix},\qquad
  L(X)=\begin{pmatrix}I&0\\X&I\end{pmatrix},
\]
where the blocks have size $d$.  Urschel~\cite[Theorem~1]{Urschel}
proved that six such factors suffice for every element of
$\mathrm{SL}_{2d}(\R)$.  For rounding we need a bound on the norms of
the individual factors.  We give a longer factorization that makes
this bound explicit.

For an invertible matrix $T$ put
$\rho(T)=\max\{\norm{T},\norm{T^{-1}}\}$.  This quantity is
submultiplicative, and $\rho(U(X)),\rho(L(X))\le 1+\norm{X}$ since
inversion negates the shear parameter.  Write
$[X,Y]=XYX^{-1}Y^{-1}$.

\begin{lemma}\label{lem:approx-commutators}
Every $T\in\mathrm{SL}_d(\R)$ has a factorization
\[
  T=[X_1,Y_1][X_2,Y_2]
\]
in which $X_1,Y_1,Y_2$ are orthogonal and $\rho(X_2)\le\rho(T)$.
\end{lemma}

\begin{proof}
Write $T=QH$ by polar decomposition.  Here $Q\in\mathrm{SO}(d)$ and
$H$ is positive definite with determinant one and $\rho(H)=\rho(T)$.
By the real spectral decomposition of an orthogonal matrix, $Q$ acts
by rotations on mutually orthogonal two-planes and fixes their
orthogonal complement.  In particular, the $-1$ eigenspace has even
dimension since $\det Q=1$, so it contributes rotations through $\pi$.
On a plane where $Q$ rotates through $\theta$, let $X_1$ rotate
through $\theta/2$ and let $Y_1$ reflect in a line.  Conjugation by
$Y_1$ inverts the rotation, so $[X_1,Y_1]=X_1^2$ there.  Taking both
maps to be the identity on the fixed space gives $[X_1,Y_1]=Q$.

Write the eigenvalues of $H$ as $e^{u_1},\ldots,e^{u_d}$.  The $u_i$
sum to zero and satisfy $|u_i|\le \log\rho(T)$.  Order them so that
the partial sums $v_j=\sum_{i=1}^j u_i$ obey the same bound.  If the
current sum is nonzero, choose a remaining term of the opposite sign.
Such a term exists since the remaining terms sum to the negative of
the current sum.  If the sum is zero, choose any remaining term.
In either case $|v_j|\le\max\{|v_{j-1}|,|u_j|\}$, starting at $v_0=0$.

In the resulting orthonormal eigenbasis of $H$, let
$X_2=\diag(e^{v_1},\ldots,e^{v_d})$ and let $Y_2$ send $e_j$ to
$e_{j+1}$ cyclically.  Since $v_d=v_0=0$, the $j$th diagonal entry of
$[X_2,Y_2]$ is $e^{v_j-v_{j-1}}=e^{u_j}$.  Thus $[X_2,Y_2]=H$, and
the bounds on the partial sums give $\rho(X_2)\le\rho(T)$.  When
$d=1$ all four matrices can be taken to be the identity.
\end{proof}

\begin{lemma}\label{lem:approx-shears}
If $G\in\mathrm{SL}_{2d}(\R)$ and $\rho(G)\le K$, then $G$ is a
product of $31$ block shears $g_i$ with $\rho(g_i)\le 14K^4$.
\end{lemma}

\begin{proof}
We first make the upper left block invertible while controlling its
inverse.  Write the first $d$ columns of $G$ as
$QR$, where $Q$ has orthonormal columns and block rows $Q_1,Q_2$.
For any $x\in\R^d$ we have
$\norm{Rx}=\norm{G(x,0)}$, so $\rho(R)\le K$.  Since
$Q_1^{\mathsf T}Q_1+Q_2^{\mathsf T}Q_2=I$, one orthogonal change of
coordinates on the right diagonalizes both Gram matrices.  Absorbing
the inverse change into $R$ preserves its norm bounds.  The columns
of each $Q_i$ are now pairwise orthogonal.  Normalizing the nonzero
columns and completing to orthonormal bases gives the first $d$
columns of $G$ in the form
\[
  \begin{pmatrix}H_1 C\\ H_2 S\end{pmatrix}R,\qquad C^2+S^2=I,
\]
where $H_1,H_2$ are orthogonal and $C,S$ are nonnegative diagonal.
Consequently
\[
  G'=U(H_1H_2^{\mathsf T})G
      =\begin{pmatrix} E & W\\ J & Z\end{pmatrix},
  \qquad E=H_1(C+S)R.
\]
Each diagonal entry of $C+S$ is at least one, so
$\norm{E^{-1}}\le K$.  Also $\rho(G')\le 2K$, which bounds the norm
of each of its blocks.

Block elimination gives
\[
  L(-JE^{-1})G'U(-E^{-1}W)=\diag(E,F),\qquad F=Z-JE^{-1}W.
\]
The two eliminating shears have $\rho$ at most $1+2K^2$.  We have
$\norm{F}\le 2K+4K^3$, and $\norm{F^{-1}}\le 2K$ since $F^{-1}$ is
the lower right block of $(G')^{-1}$.  Hence $T=EF$ has determinant
one and $\rho(T)\le (2K)(6K^3)=12K^4$.

For invertible $X$ put $D(X)=\diag(X,X^{-1})$.  Multiplication gives
\begin{align*}
  \diag(E,F)&=D(E)\diag(I,T),\\
  \diag(I,[X,Y])&=D(X^{-1})D(Y^{-1})D(YX).
\end{align*}
By Lemma~\ref{lem:approx-commutators}, $\diag(E,F)$ is therefore a
product of seven matrices $D(X)$ with $\rho(X)\le 12K^4$.  Indeed,
in each commutator $[X,Y]$ the matrix $Y$ is orthogonal, so
$\rho(YX)=\rho(X)$.  Finally,
\[
  D(X)=U(X-I)L(I)U(X^{-1}-I)L(-X),
\]
since the product of the first three factors has block rows
$(X,0)$ and $(I,X^{-1})$.  Each of the four shears has $\rho$ at
most $2+12K^4\le 14K^4$.  Undoing the three preliminary shears gives
$4\cdot 7+3=31$ factors with the asserted bound.
\end{proof}

\subsection{A product with prescribed reduction modulo two}
Between the rounded shears we insert matrices $sI+J$ with $J^2=0$.
Dividing by $s$ makes such a factor close to the identity for large
$s$.  In the integral product, the term obtained by selecting $J$ at
every position will determine the reduction modulo two.
We need the scaled inverse $t^2W^{-1}$ to be integral as well.
For the resulting basis $B$ this will ensure
$P\Z^N\subseteq B\Z^N$, allowing us to identify the lattice by
its residues modulo $P=t^2$.

\begin{lemma}\label{lem:approx-product}
Let $r\ge 2$ be even, and let $g_1,\ldots,g_{r-1}$ be block shears
whose parameters have entries in $2^{-b}\Z$ for an integer $b\ge 0$.
Set
\[
  J_i=\begin{cases}
    \left(\begin{smallmatrix}0&I\\0&0\end{smallmatrix}\right)
       &\text{if $i$ is odd},\\[3pt]
    \left(\begin{smallmatrix}0&0\\I&0\end{smallmatrix}\right)
       &\text{if $i$ is even}.
  \end{cases}
\]
Take powers of two $s_i\ge 2^{2b+1}$, put $t=\prod_{i=1}^r s_i$, and
form
\[
  W=(s_1 I+J_1)g_1(s_2 I+J_2)\cdots g_{r-1}(s_r I+J_r).
\]
Then $W$ and $t^2 W^{-1}$ are integral,
$\det W=t^N$, and $\bar W=\diag(I_d,0)$.
\end{lemma}

\begin{proof}
The determinant follows from triangularity.  For each $i$ we have
\[
  J_i(g_i-I)J_{i+1}=0,\qquad
  J_{i+1}(g_i^{-1}-I)J_i=0.
\]
Indeed the middle matrix has just one possible nonzero block, in the
same position as that of one of its two neighbors.  Thus in the
expansion of $W$ the term containing no $s_i$ equals
$J_1J_2\cdots J_r=\diag(I_d,0)$.

Consider a term in which we select $j\ge 1$ scalar factors $s_i I$.
We can replace $g_i$ by the identity whenever both $J_i$ and $J_{i+1}$
occur.  At most $2j$ shears remain, since each selected scalar factor
has at most two neighbors.  The denominator contributed by these
shears divides $2^{2bj}$, and the product of the selected $s_i$ is
divisible by $2^{(2b+1)j}$.  The term has even integral entries.

Since $(s_i I+J_i)^{-1}=s_i^{-2}(s_i I-J_i)$, we have
\[
  t^2 W^{-1}=(s_r I-J_r)g_{r-1}^{-1}(s_{r-1} I-J_{r-1})
       \cdots g_1^{-1}(s_1 I-J_1).
\]
The second vanishing identity gives the same denominator bound in
reverse order, and the term without scalar factors is
$(-1)^rJ_r\cdots J_1$.  This proves integrality of the scaled inverse.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:approximation}]
Take a signed permutation matrix $V$ carrying $I$ to
$\{1,\ldots,d\}$, with one sign adjusted if necessary to make
$\det V=1$.  Signs disappear modulo two.  Only the exterior basis
vector indexed by $I$ survives application of
$\bigwedge^d(\pr_1\bar V)$, so this map extracts $u_I$.

Apply Lemma~\ref{lem:approx-shears} to $G=L(-I_d)AV^{-1}$ with
$K=2N^p$.  We obtain
\[
  A=L(I_d)g_1\cdots g_{31}V.
\]
Put $a_p=4p+8$.  Then $\norm{g_i}\le14(2N^p)^4\le N^{a_p}$,
since $N\ge2$.  Put $c_p=125p+325$ and $b=\lceil c_p\log_2 N\rceil$.
Then $C\ge8\,000(p+3)\ge32(2c_p+3)$.
Since $b\le c_p\log_2 N+1$ and $\log_2 N\ge1$, we have
$\lceil C\log_2 N\rceil\ge32(2b+1)$.  We may therefore write
$t$ as a product of $32$ powers of two $s_i\ge 2^{2b+1}$, assigning
any excess exponent to the first factor.

Round each entry of each shear parameter to a nearest multiple of
$2^{-b}$, giving shears $\widetilde g_i$.  Use these shears and
$r=32$ in Lemma~\ref{lem:approx-product} to form $W$, and set
$B=L(I_d)WV$.  The two outside factors are integral with integral
inverses.  It follows that $B$ and $PB^{-1}$ are integral and that
\[
  \det B=t^N=P^d,\qquad
  \bar B=\begin{pmatrix}I&0\\I&0\end{pmatrix}\bar V.
\]
In particular $\pr_1\bar B=\pr_1\bar V$, giving the desired coordinate
functional.

To identify the lattice, write $\Gamma=B\Z^N$.  Integrality of
$PB^{-1}$ gives $P\Z^N\subseteq\Gamma$.  Thus the image of $\Gamma$
in $(\Z/P\Z)^N$ has order $P^N/\det B=P^d$.  The first $d$ rows of
$B$ have a $d\times d$ minor of odd determinant by the displayed
reduction.  This minor is invertible modulo $P$, so the image projects
onto $(\Z/P\Z)^d$ in the first block.  The orders agree, making this
projection an isomorphism.  Its inverse has the form $x\mapsto(x,Mx)$
for a matrix $M$ over $\Z/P\Z$.  Reducing modulo two, the two blocks
of every image vector agree, so $\bar M=I_d$.  Taking the full
preimage in $\Z^N$ gives $\Gamma=\Lambda_M$.

It remains to prove the norm bound.  Compare $B/t$ with
the product for $A$ by placing $32$ identity matrices in $A$ at the
positions of the factors $I+s_i^{-1}J_i$.  The two products now have
$65$ factors each.  Rounding changes a shear by at most $d\,2^{-b}$
in operator norm, by the Frobenius norm bound.  Each inserted factor
differs from the identity by $s_i^{-1}\le 2^{-b}$.  Hence the error
per factor is at most $N2^{-b}\le1$.  In either product the $31$
shears in the variable positions have norm at most $2N^{a_p}$ and
all other factors have norm at most $2$.  Replacing one factor at a
time and multiplying on the right by $A^{-1}$ gives
\[
  \norm{(B/t)A^{-1}-I_N}
  \le 65N2^{-b}\,2^{64} N^{31a_p}N^p
  \le 65\cdot 2^{64} N^{1+31a_p+p-c_p}.
\]
The last exponent is $-76$.  Since $N\ge2$, the bound is at most
$65\cdot 2^{-9}N^{-3}<N^{-3}$.
\end{proof}

\section{Proof of the algebraic reduction}\label{sec:conclusion}

\begin{proof}[Proof of Theorem~\ref{thm:reduction}]
A marked cycle is essential.  Proposition~\ref{prop:dictionary} and
Theorem~\ref{thm:equivalence} therefore give
\[
  f_N\le a_N\le b_N(P)
\]
for every even $N$ and every power of two $P\ge2$.

For the upper bound we track coordinate area through stabilization
and approximation.  If $D$ is an invertible linear map and each
column has $\ell^1$-norm at most $H$, then
\begin{equation}\label{eq:column-bound}
  \mathcal A(D_*Z)\le H^k\mathcal A(Z)
\end{equation}
for every polyhedral $k$-chain $Z$.  Indeed, the image of each
coordinate $k$-vector is a wedge of $k$ columns of $D$.  Expanding
the wedge shows that the sum of its absolute coefficients is at most
the product of the $\ell^1$-norms of the columns.  Apply the triangle
inequality to the tangent vector of each simplex.

Fix $m=2q$, so $N=3m$ and $d=m+q$.  Take an extremal lattice $L$
from Proposition~\ref{prop:shape} and scale it to covolume one.
Let $z$ be any essential polyhedral $q$-cycle on $T_L$.  Rotate
the lattice and the cycle together as in Lemma~\ref{lem:mean}, so
that
\[
  \mathcal A(z)\le\mu_q\mathbf M(z).
\]
Since $\lambda_m(L)\le(q+1)^2\lambda_1(L)\le m^2\lambda_1(L)$,
Proposition~\ref{prop:stabilization} with $p=2$ gives a stabilized
lattice $\widehat L$ with a basis $A\in\mathrm{SL}_N(\R)$ satisfying
$\norm{A},\norm{A^{-1}}\le m^{88}\le N^{88}$.
Keep the ambient coordinate axes of the orthogonal product.
The basis $A$ will serve only to specify periods and homology
coordinates.  For the essential product cycle $\widehat z$ of
\eqref{eq:product}, the factors $R^{-m}$ cancel to give
\begin{equation}\label{eq:stabilized-cost}
 \frac{\mathcal A(\widehat z)}{\Delta_d(\widehat L)}
 \le \frac{\mathcal A(z)}{\Delta_q(L)}
 \le \mu_q\frac{\mathbf M(z)}{\Delta_q(L)} .
\end{equation}

Write $h$ for $[\widehat z]$ in the exterior basis determined by $A$.
Choose $I$ with $h_I=1$.  Proposition~\ref{prop:approximation}
applies to $A,I$ with $p=88$ since $8\,000(88+3)<10^6\le C$.
Write $t=2^{\lceil C\log_2 N\rceil}$, so $P_N=t^2$.
Let $B$ be the resulting basis of $\Lambda_M$ and put $S=BA^{-1}$.
The map $S$ carries the basis $A$ to the basis $B$, so the class
of $S_*\widehat z$ in the latter basis still has coordinates $h$.
The columns of $\bar B$ give the ambient coordinates of the
periods modulo two.  Thus the horizontal projection of the new
cycle has degree
\[
  \bigl(\textstyle\bigwedge^d(\pr_1\bar B)\bigr)h=h_I=1 .
\]
In particular the cycle is marked.

Since $\norm{S/t-I_N}\le N^{-3}$, each column of $S/t$ has
$\ell^1$-norm at most $1+\sqrt N\,N^{-3}\le1+N^{-2}$.
Every singular value is at least $1-N^{-3}\ge1-N^{-2}$.
Set $\eta=N^{-2}$.  By \eqref{eq:column-bound} and the lower
bound on singular values,
\[
 \mathcal A(S_*\widehat z)\le t^d(1+\eta)^d\mathcal A(\widehat z),
 \qquad
 \Delta_d(\Lambda_M)\ge t^d(1-\eta)^d\Delta_d(\widehat L).
\]
Proposition~\ref{prop:transfer} gives a cubical representative of
the same marked class with at most $\mathcal A(S_*\widehat z)$ cells.
Proposition~\ref{prop:dictionary} and \eqref{eq:stabilized-cost}
therefore give
\[
 \begin{aligned}
 b_N(P_N)
   &\le \frac{W(M,P_N)}{\Delta_d(\Lambda_M)}
    \le \frac{\mathcal A(S_*\widehat z)}{\Delta_d(\Lambda_M)}\\
   &\le \left(\frac{1+\eta}{1-\eta}\right)^d
       \mu_q\frac{\mathbf M(z)}{\Delta_q(L)}
    \le \frac{N}{N-1}\,\mu_q\frac{\mathbf M(z)}{\Delta_q(L)}.
 \end{aligned}
\]
Indeed $(1+\eta)^d/(1-\eta)^d\le(1-\eta)^{-N}$ and
$(1-\eta)^N\ge 1-N\eta$ by Bernoulli's inequality.
The rotation, the basis and $M$ may all depend on $z$.  The modulus
and the minimum on the left do not.  Taking the infimum over $z$
proves the upper bound with $f_m$ in \eqref{eq:reduction}.  Finally
$\mu_q\le\sqrt{\binom{2q}{q}}\le 2^q/\sqrt2$, since the two binomial
coefficients adjacent to the central one have sum at least as large
as the central one.  As $N\ge6$, we have $N/(N-1)\le6/5<\sqrt2$.

If $f_N\ge c^N$ for every even $N$, the first inequalities in
\eqref{eq:reduction} give \eqref{eq:target}.  Conversely, the weight
bound gives
\[
  f_m\ge2^{-q}b_{3m}(P_{3m})\ge(c^3/\sqrt2)^m
\]
for every even $m$.  This is the geometric conjecture with base
$c^3/\sqrt2$.  Theorem~\ref{thm:equivalence} completes the proof.
\end{proof}

\end{document}